\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Closed points with prescribed completions}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Closed Points with Prescribed Completions in a Fixed Linear System},
  pdfkeywords={Curves, closed points, local fields, linear systems, Hilbert irreducibility}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{nelement}{2209}
  \pdfglyphtounicode{dashedarrowright}{21E2}
  \pdfglyphtounicode{notlessequal}{2270}
  \pdfglyphtounicode{subsetnoteql}{228A}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txmia/M}{1D510}
  \pdfglyphtounicode{tfm:txsy/L}{2112}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\A}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\LL}{\mathcal L}
\newcommand{\ol}{\overline}
\newcommand{\imA}{\mathcal I}
\newcommand{\sym}{\mathfrak S}
\newcommand{\hd}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Gal}{Gal}

\begin{document}
\title{Closed Points with Prescribed Completions\\in a Fixed Linear System}

\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
On a smooth projective geometrically integral curve over a number field, when does a given linear system contain a single closed point with prescribed completions? In sufficiently large degree the only condition is that, at each specified place, some tuple over the prescribed \'etale algebra represent the class. All entries may coincide. At finite places the resulting point can approximate the given tuples arbitrarily closely. In the absence of real conditions the degree bound depends only on the genus, and eleven suffices in genus two. At real places we give a parity test in large degree and explicit counterexamples to uniformity in every genus at least two. The normal closures can have full symmetric group and be successively linearly disjoint. Applications include a criterion for approximation by fields carrying a point and a semilinearity theorem for local factor multiplicities on varieties.

\end{abstract}

\noindent\textbf{Keywords:} closed points, linear systems, local fields, zero-cycles, Hilbert irreducibility.

\noindent\textbf{2020 Mathematics Subject Classification:} 14G05, 14H40, 11G30, 11S05, 12E30.

\section{Which completions can a closed point have?}

Let \(C\) be a smooth projective geometrically integral curve of genus \(g\) over a number field \(k\). Suppose \(P\in C(k)\). Can a single closed point linearly equivalent to \(nP\) be totally split at one place, generate a given totally ramified field at another, and have a specified real signature? For large \(n\) all these requirements can be met at once. We can even choose the places and the local algebras \emph{after} fixing \(n\).

The essential issue is already local. The divisor \(nP\) is the sum of the conjugates of the constant point over every algebra of dimension \(n\) that is \'etale over the local field. Yet its support is just one point. We must separate the conjugates while preserving the class and the action of the local Galois group.

\subsection{The local condition}
From now on we drop the rational point assumption. For a field extension \(K/k\), a finite \'etale \(K\)-algebra \(R\) of dimension \(n\) and \(x\in C(R)\), put
\begin{equation}\label{sum}
 [x]_R=\sum_{\sigma:R\to\ol K} x^\sigma,\qquad
 \imA_R(C)=\{[\OO_{C_K}([x]_R)] : x\in C(R)\}
             \subseteq \Pic^n_{C_K/K}(K).
\end{equation}
For instance, if \(R=K\times F\) with \(F/K\) quadratic, a tuple \((P,Q)\) gives \(P+Q+\bar Q\), even when \(Q=P\). The sum in \eqref{sum} runs over all \(K\)-algebra maps to a fixed algebraic closure. It is an effective divisor over \(K\). We allow coincident images and retain \(R\) in the input. A reduced effective divisor has \emph{algebra} \(R\) if its algebra of global functions is isomorphic to \(R\) over \(K\). This holds for \([x]_R\) when its \(n\) geometric points are distinct.

We use actual line bundles, whose classes inject into the rational points of the Picard scheme by descent. A rational point of the Picard scheme need not itself be represented by a line bundle. Write \(|\LL|\) for the complete linear system of a line bundle \(\LL\).

\begin{theorem}[Prescribed completions]\label{main}
There is an integer \(N(C/k)\) that works also after any finite extension of the base field. Let \(\LL\) be a line bundle on \(C\) of degree \(n\ge N(C/k)\) and \(U\subseteq C\) a nonempty open. Fix a finite set \(T\) of places of \(k\) and any finite \'etale \(k_v\)-algebra \(R_v\) of dimension \(n\) at each \(v\in T\). The following conditions are equivalent.
\begin{enumerate}
\item The class of \(\LL_{k_v}\) belongs to \(\imA_{R_v}(C)\) for every \(v\in T\).
\item There is a degree-\(n\) closed point \(z\in U\) in \(|\LL|\) such that
\[
                  k(z)\otimes_k k_v\simeq R_v\qquad(v\in T).
\]
\end{enumerate}
When the conditions hold, fix at each finite \(v\in T\) a witness \(x_v\in C(R_v)\) for \textup{(i)} and an arbitrary neighborhood of \(x_v\). The isomorphisms in \textup{(ii)} may be chosen so that the induced \(R_v\)-points lie in these neighborhoods. There are infinitely many such \(z\). The normal closures of their residue fields can have group \(\sym_n\), each linearly disjoint over \(k\) from the compositum of the previous normal closures and any given finite extension of \(k\).
\end{theorem}

\begin{theorem}[Dependence of the threshold]\label{threshold}
If \(T\) contains no real place, a bound \(N_{\rm fin}(g)\) depending only on \(g\) suffices in Theorem~\ref{main}. For \(g\ge2\) any such universal bound is at least \(2g+1\). In genus two one can take \(N_{\rm fin}(2)=11\). For \(g=0,1\) the bound two works at all places. If real places are allowed, no bound depending only on \(g\) works for any fixed \(g\ge2\), even over \(\Q\) with \(\LL=\OO_C(nP)\) for a rational point \(P\) and \(R_\infty=\R^n\).
\end{theorem}

\begin{corollary}\label{replace}
Let \(E\) be a finite \'etale \(k\)-algebra of dimension \(n\ge N(C/k)\) and let \(x\in C(E)\). Fix a nonempty open \(U\subseteq C\). For any finite \(T\) one can replace \(E\) by a field \(M\) of the same degree with the same completions at \(T\), generated by a closed point of \(U\) linearly equivalent to \([x]_E\). The disjointness and group assertions of Theorem~\ref{main} hold. In particular, if \(C(k)\ne\varnothing\), every collection of the \(R_v\) in that theorem occurs on \(U\).
\end{corollary}
\begin{proof}
Apply the theorem to \(\OO_C([x]_E)\) and \(R_v=E\otimes_k k_v\). For the last assertion take the class of \(nP\) for \(P\in C(k)\) and use \(P\) over each of the given algebras.
\end{proof}

\subsection{Earlier work and the role of the class}
Gabber, Liu and Lorenzini \cite[Proposition~7.5]{GLL} obtain closed points of every sufficiently large degree divisible by the index on a positive-dimensional regular, generically smooth irreducible variety over a Hilbertian field. For suitable finite \'etale covers, Kadets \cite[Theorem~1.1]{Kadets} also controls specialization of the cover at points with symmetric normal closure, uniformly after finite base change.

Moret-Bailly \cite[Theorem~1.3]{MB} constructs points over extensions subject to local splitting and approximation conditions. In the setting of curves over totally real fields, Dieulefait \cite[Proposition~2.3]{Dieulefait} obtains symmetric normal closures in arbitrarily large degrees with avoidance and approximation in a prescribed Galois field at each place. Here the degree and class are fixed first. A single place can require several different fields, including non-Galois extensions with arbitrary repetitions.

Bal\c{c}ik, Chan, Liu and Viray \cite[Theorems~1.1, 1.3 and 4.2]{BCLV} study local behavior of fibers of maps of curves, in particular under good reduction hypotheses. Their Lemma~5.2 uses Hilbert irreducibility to retain specified local fibers. Our global step in Section~\ref{hilbert} likewise starts with reduced local divisors. The main problem is to produce them in a fixed class from possibly coincident tuples in \eqref{sum}, even at places of bad reduction.

At finite places we solve trace equations for the leading terms of the local Abel map, then lift analytically (Section~\ref{finite}). A bound of Wooley \cite{Wooley} makes this uniform over the local fields. At real places we give a test in terms of the connected components of \(C(\R)\) and exhibit a family over \(\Q\) in which the class of \(nP\) forces every real entry to equal \(P\) (Section~\ref{real}). We compare the latter phenomenon with work on totally real divisors in that section.

Example~\ref{quintic} computes a quintic point field. In Section~\ref{fields}, Theorem~\ref{closure} and Corollary~\ref{adaptive} describe what finitely many completions can detect about fields carrying a point. Section~\ref{vectors} extends the replacement in Corollary~\ref{replace} to varieties with finitely many allowed local factors. Corollaries~\ref{semi} and~\ref{any} treat finite-type schemes and degree sets, respectively.

\section{Separating points at finite places}\label{finite}

Let \(K\) be a local field of characteristic zero. In this section and the next, \(C/K\) can be any smooth projective geometrically integral curve. For a finite \'etale \(K\)-algebra \(R\) of dimension \(n\) consider the morphism
\[
 \alpha_R:\Res_{R/K}(C_R)\longrightarrow\Pic^n_{C/K},
                 \qquad x\longmapsto [\OO_C([x]_R)] .
\]
After a splitting extension this is the sum map on \(C^n\). Its image on \(K\)-points is precisely \(\imA_R(C)\). Keeping the factors labelled before passing to the symmetric power is useful at collisions.

\subsection{Moving inside a smooth fiber}

We use a simple consequence of the local implicit function theorem. If \(x\) is a smooth \(K\)-point of a variety, the unique geometric component through \(x\) is defined over \(K\), and every sufficiently small analytic neighborhood of \(x\) is Zariski dense in that component. Indeed local \'etale coordinates give an open ball, and the image of a proper closed subset of the component has smaller dimension. Thus one can avoid finitely many geometric closed subsets through \(x\) if, for each of them, some tangent vector to the component is not tangent to that subset.

\begin{lemma}\label{moving}
Let \(n=\dim_K R\ge\max(2,2g)\). If \(d\alpha_R\) is surjective at \(x\in C(R)\), then in its fiber there are tuples arbitrarily close to \(x\) with distinct geometric entries outside any prescribed finite set. Surjectivity holds whenever no nonzero regular differential vanishes at every geometric entry.
\end{lemma}
\begin{proof}
After splitting \(R\), the dual differential sends a regular differential to its evaluations at the entries of the tuple. This follows by adding the tangent maps of the Abel--Jacobi maps of the individual factors. This proves the surjectivity criterion, including genus zero where the target tangent space is zero.

The fiber is smooth at \(x\). At two coincident entries choose a nonzero tangent vector at one and its negative at the other, leaving all other entries fixed. This vector lies in the kernel and is transverse to that diagonal. By local density we may thus separate all entries simultaneously. This step only requires surjectivity.

At the resulting tuple, removing one entry still leaves at least \(2g-1\) distinct points. No nonzero regular differential vanishes there, by the degree of the canonical bundle. We can therefore prescribe a motion of any one entry and cancel it with the others. The same density argument now avoids all forbidden points while preserving distinctness.
\end{proof}

For \(g=1\) the differential is always onto, since a nonzero regular differential has no zeros. In higher genus it suffices to start with \(2g-1\) distinct entries.

\subsection{A trace calculation uniform in the local field}

Assume now that \(K\) is a finite extension of \(\Q_p\), with \(p\) arbitrary. For \(m\ge2\) put
\begin{equation}\label{bound}
 \Phi_m=\left\lceil\exp\big(8(\log m)^2\big)\right\rceil,\qquad
 B_m=1+m(2\Phi_m)^{2^{m-1}-1}.
\end{equation}
We record why \(B_m\) variables suffice for a nontrivial common zero of one form of each degree \(1,\ldots,m\) over \(K\). The bound is coarse, but it is independent of both \(p\) and \([K:\Q_p]\).

Write \(V_d(r_d,\ldots,r_1)\) for the largest number of variables in a system with \(r_i\) forms of degree \(i\) and only the trivial zero. By Wooley \cite[Lemma~2.2 and Section~3(b)]{Wooley}, with \(\Phi=\Phi_m\) bounding the diagonal invariants in degrees \(2\le d\le m\),
\[
 V_d(r_d,\ldots,r_1)\le r_d\Phi+V_{d-1}(s_{d-1},\ldots,s_1),
 \qquad s_j=\sum_{i=j}^d r_i(r_d\Phi)^{i-j}.
\]
If \(r_i\le A^{d+1-i}\) for \(A\ge1\), the geometric sum gives
\[
 s_j\le 2 A^{d+1-j}\Phi^{d-j}\le(2A^2\Phi)^{d-j}\qquad(j<d).
\]
Starting at \(A_0=1\), take \(A_{t+1}=2\Phi A_t^2\). Each cost \(r_d\Phi\) is at most \(A_{t+1}\) at step \(t\). Since \(V_1(r_1)=r_1\), the total is at most \(m A_{m-1}=B_m-1\).

\begin{lemma}[Vanishing moments]\label{mom}
For every finite \'etale \(K\)-algebra \(R\) of dimension \(r\ge B_m\) there is a \(u\in R\) with distinct nonzero geometric coordinates such that
\begin{equation}\label{moments}
                  \Tr_{R/K}(u^j)=0\qquad(1\le j\le m).
\end{equation}
The differentials of the \(m\) trace polynomials at \(u\) are independent.
\end{lemma}
\begin{proof}
Apply the preceding bound to the \(m\) forms \(\Tr_{R/K}(z^j)\) in the \(r\) coordinates of \(z\), obtaining a nonzero solution of \eqref{moments}.

Over \(\ol K\) these equations are the consecutive power sums. We recall the Vandermonde argument, cf.\ \cite[Theorem~2.6]{CSS}. If a nonzero solution has \(q\le m\) distinct nonzero entries \(a_i\) of multiplicities \(c_i\), then
\[
             (a_i^j)_{1\le j,i\le q}(c_1,\ldots,c_q)^{\rm t}=0 .
\]
The matrix is invertible and the positive integers \(c_i\) are nonzero in characteristic zero. Thus at least \(m+1\) distinct nonzero entries occur. The Jacobian \((jz_i^{j-1})\) has rank \(m\), even after deleting one column. We can therefore move any one coordinate away from zero in the tangent space of the fiber. At a collision the difference of the two coordinate vectors separates the entries. As in Lemma~\ref{moving}, local density on the smooth component yields a \(K\)-solution avoiding all these hyperplanes.
\end{proof}

\subsection{Moving a large multiple of one point}

\begin{lemma}[Lifting near a constant tuple]\label{one}
Suppose \(g\ge2\), \(P\in C(K)\) and \(\dim_K R=r\ge B_{2g-1}\). In every neighborhood of the constant tuple \(P\) in \(C(R)\) there is a tuple with distinct geometric entries, all different from \(P\), whose divisor is linearly equivalent to \(rP\).
\end{lemma}
\begin{proof}
Write \(J=\Pic^0_{C/K}\) and take a local parameter \(t\) at \(P\). Compose \(y\mapsto [y-P]\) with the analytic logarithm of \(J\) on a small neighborhood of zero. For clarity, choose invariant differentials dual to a basis of the tangent space. They are closed since \(J\) is commutative. Their local primitives vanishing at zero give the logarithm. In local coordinates one can integrate formally along the radial parameter, since the denominators from integration have at most polynomial \(p\)-adic growth. The resulting series converge on a smaller polydisk. Invariance under addition gives additivity there by differentiation in both variables and evaluation at zero. The invertible linear part gives local injectivity. The pullback by the Abel--Jacobi map identifies invariant differentials on \(J\) with regular differentials on \(C\). In suitable linear coordinates the resulting series are
\begin{equation}\label{orders}
        f_i(t)=t^{e_i}+O(t^{e_i+1}),\qquad
                  1\le e_1<\cdots<e_g\le 2g-1 .
\end{equation}
Indeed their derivatives form a basis of the regular differentials. Row reduction on Taylor coefficients gives distinct orders of vanishing, each at most \(2g-2\). Integration raises the orders by one, and we rescale the leading coefficients.

The lifting step needs only a solution \(u\) of the \(g\) equations \(\Tr_{R/K}(u^{e_i})=0\) with nonzero distinct geometric entries and independent differentials. Lemma~\ref{mom} with \(m=2g-1\) gives such a solution, since we use a subset of the moment rows. Substitute \(t=\epsilon z\), where \(\epsilon\in K\) and \(z\in R\), and set
\begin{equation}\label{lift}
 F_i(\epsilon,z)=\epsilon^{-e_i}\Tr_{R/K}\big(f_i(\epsilon z)\big).
\end{equation}
These functions are analytic near \((0,u)\), including at \(\epsilon=0\), with \(F_i(0,z)=\Tr_{R/K}(z^{e_i})\). For convergence one may work in a finite splitting field with all coordinates of \(z\) bounded. The derivative in \(z\) at \((0,u)\) is onto by this independence. Fixing complementary coordinates, the implicit function theorem gives \(z(\epsilon)\to u\) solving all \(g\) equations as \(\epsilon\to0\).

For small nonzero \(\epsilon\) the inverse parameter map yields the required \(R\)-point. Over a splitting field all conjugate entries are distinct and different from \(P\). The sum of their Abel images is near zero and has logarithm zero by \eqref{lift}. It is therefore zero. Descent of equality of the two line bundle classes gives linear equivalence over \(K\). The analytic radius may depend on the curve and the splitting field. The lower bound on \(r\) does not.
\end{proof}

\begin{proposition}[Finite-place separation]\label{nonarch}
Set \(N_{\rm fin}(0)=N_{\rm fin}(1)=2\), \(N_{\rm fin}(2)=11\), and for \(g\ge3\) set
\[
 N_{\rm fin}(g)=\max\{2g+2,\ (2g-2)(B_{2g-1}-1)+1\}.
\]
Here \(B_m\) is as in \eqref{bound}. For \(n=\dim_K R\ge N_{\rm fin}(g)\), every tuple in \(C(R)\) can be approximated arbitrarily closely in its \(\alpha_R\)-fiber by tuples with distinct geometric entries avoiding a prescribed finite set.
\end{proposition}
\begin{proof}
For \(g=0,1\) use Lemma~\ref{moving}. For \(g\ge2\) we can assume the differential of \(\alpha_R\) is not onto. All geometric images then lie in the zero divisor of one nonzero regular differential. In particular there are at most \(2g-2\) of them. Group the factors of \(R\) by their image closed point \(y\) on \(C\). Each group is an \'etale algebra \(R_y\) over \(K(y)\) via the given point. With \(r_y=\dim_{K(y)}R_y\),
\[
             n=\sum_y [K(y):K]\,r_y,\qquad
                    \sum_y [K(y):K]\le 2g-2 .
\]
\hd{Genus at least three} The bound on \(n\) gives some \(r_y\ge B_{2g-1}\). Apply Lemma~\ref{one} over \(K(y)\) to the tautological point and \(R_y\). The neighborhoods of the distinct conjugates of \(y\) may be chosen disjoint. Summing over these conjugates preserves the class over \(K\), by pushforward of linear equivalence. The new tuple has at least \(2g\) distinct images, so Lemma~\ref{moving} separates all remaining entries and avoids the finite set. Both moves can be made in the original neighborhood.

\hd{Genus two}
At an ordinary point the exponents in \eqref{orders} are \((1,2)\), and at a Weierstrass point they are \((1,3)\). Indeed the canonical system is a base point free pencil of degree two. If there are two distinct geometric images, their sum is a canonical divisor, so both are ordinary. Some \(r_y\) is then at least six. With only one geometric image it is rational and \(r_y=n\ge11\).

Work over \(K(y)\) with the block of size \(r=r_y\). For the second exponent \(e\) we need a smooth solution of
\[
                       \Tr(z)=\Tr(z^e)=0.
\]
For \(e=3\) these are the Hermite--Joubert trace conditions, cf.\ \cite{Reichstein}. We use the classical single-form theorems over finite extensions of \(\Q_p\). Five variables suffice for a quadratic and ten for a cubic \cite[Introduction]{Zahid}.

The trace-zero space has dimension \(r-1\). For \(e=2\) a nonzero quadratic zero on it has independent trace rows, since dependence would make all coordinates equal. For \(e=3\), dependence at a nonzero solution forces the geometric coordinates to be \(\pm a\) for one \(a\ne0\), with equal numbers of each sign. For odd \(r\) this is impossible and the cubic theorem applies directly. For even \(r\ge12\) the bad vectors lie on finitely many geometric lines. A general ten-dimensional subspace of the trace-zero space avoids them off the origin, since \(r-1\ge11\) and the base field is infinite. Apply the cubic theorem on this subspace.

As in Lemma~\ref{mom}, opposite tangent motions first separate equal entries. At distinct entries the trace rows remain independent after deletion of one column, since a common value of \(z_i^{e-1}\) permits at most two distinct \(z_i\). We can thus avoid zero entries as well. The lifting step of Lemma~\ref{one} now applies with these two exponents. The moved block alone has at least six distinct images. Summing over conjugates and applying Lemma~\ref{moving} finishes the proof.
\end{proof}

\section{Real signatures and the limits of uniformity}\label{real}

An effective divisor over \(\R\) is \emph{totally real} if all points of its support are real. When \(C(\R)\ne\varnothing\), let \(s(C)\) be the least nonnegative integer such that every real divisor of degree at least \(s(C)\) is linearly equivalent to an effective totally real divisor. This integer is finite by Scheiderer \cite[Remark~3.10 and Proposition~3.11]{Scheiderer}. Repetitions are allowed in its definition.

\begin{proposition}[Separation with a prescribed signature]\label{infinity}
Over \(\R\), put \(R=\R^a\times\C^b\) and \(n=a+2b\). Every class in \(\imA_R(C)\) contains a reduced divisor of algebra \(R\) avoiding any given finite set if \(n\ge N_\R(C)\), where one may take
\[
 N_\R(C)=
 \begin{cases}
  2 & g\le1,\\
  2g & g\ge2,\ C(\R)=\varnothing,\\
  \max\{2g,s(C)+2g-2\} & g\ge2,\ C(\R)\ne\varnothing .
 \end{cases}
\]
For \(g\ge2\) with real points and \(b=0\), the bound \(\max\{2g,s(C)+g\}\) suffices. Over \(\C\) it suffices that \(n\ge\max\{2,2g\}\).
\end{proposition}
\begin{proof}
Over \(\C\) a general member of the base point free system works. Over \(\R\) use Lemma~\ref{moving} for \(g\le1\). If \(C(\R)=\varnothing\), a tuple requires \(a=0\). For an actual real line bundle, Riemann--Roch and \(n\ge2g\) give a nonempty base point free system. Its real points are Zariski dense, so a general real member is reduced, avoids the finite set and consists entirely of conjugate pairs. Now let \(g\ge2\) and \(C(\R)\ne\varnothing\).

\hd{Fewer than \(g\) complex factors}
Write \(s=s(C)\). We have \(a\ge s\) and \(n-s\ge g\), also under the stated split bound when \(b=0\). Choose \(a-s\) real entries and \(b\) complex entries so that their \(n-s\) geometric images impose \(g\) independent conditions on regular differentials. Indeed this is a nonempty Zariski open condition after splitting the factors. One can select \(g\) points successively, each reducing the dimension of the remaining space of differentials. The real tuples are Zariski dense in this product of curves and Weil restrictions, by smoothness, geometric integrality and the existence of a real point. Subtract the chosen divisor from the given class, represent the remainder of degree \(s\) by a totally real effective divisor and apply Lemma~\ref{moving}.

\hd{At least \(g\) complex factors}
Keep the real entries of an input tuple. Choose one embedding of each complex factor and write \(D\) for the resulting degree-\(b\) divisor on \(C_\C\). The complex factors contribute \(D+\bar D\). We can change its first half to a divisor of class
\[
                 [D]+\xi-\bar\xi,\qquad \xi\in J(\C),\quad J=\Pic^0_{C/\R},
\]
without changing the total class. These classes are Zariski dense in \(\Pic^b(C_\C)\). Indeed the pairs \((\xi,\bar\xi)\) are Zariski dense in \(J_\C\times J_\C\), being the real points of the Weil restriction in split coordinates, and subtraction is surjective.

On the open subset of \(C_\C^b\) where no nonzero regular differential vanishes on all entries, the Abel map to \(\Pic^b(C_\C)\) is smooth. This open is nonempty by the same successive choice of \(g\) points. Its image is therefore nonempty and open. Choose the displayed class in that image, represented by a tuple with divisor \(D'\). Using \(D'\) and \(\bar D'\) now gives a real tuple to which Lemma~\ref{moving} applies.
\end{proof}

\begin{corollary}[Local images and the real test]\label{open}
In the ranges of Propositions~\ref{nonarch} and~\ref{infinity}, \(\imA_R(C)\) is compact and open in the local Picard variety. Over \(\R\), if \(C(\R)\ne\varnothing\), write \(\delta(\LL)\) for the number of connected components of \(C(\R)\) on which a real divisor for \(\LL\) has odd degree. Then
\[
             [\LL]\in\imA_{\R^a\times\C^b}(C)
                 \quad\Longleftrightarrow\quad \delta(\LL)\le a .
\]
If \(C(\R)=\varnothing\), an actual real line bundle in the stated range satisfies the condition exactly when \(a=0\).
\end{corollary}
\begin{proof}
The source on local points is compact by properness. At a tuple with distinct entries, the differential of \(\alpha_R\) is onto in these ranges. The local submersion theorem gives openness.

When \(C\) has a real point, parity of the degree on each real component determines the connected component in \(\Pic^n(\R)\), by translation to degree zero \cite[proof of Proposition~3.11]{Scheiderer}. Each odd component needs a real entry. Conversely place one on each odd component. The remaining \(a-\delta(\LL)\) real entries can be placed in equal pairs since \(a\equiv n\equiv\delta(\LL)\pmod2\). Fill the complex slots arbitrarily. The image thus meets the required component and, being open and closed, contains it. The case with no real points follows from the general real member argument above.
\end{proof}

\hd{Relation to totally real divisor bounds}
For \(g\ge2\), \(C(\R)\ne\varnothing\) and \(n\ge2g\), every component of \(\Pic^n(\R)\) meets the split image, even before imposing any bound involving \(s(C)\). Indeed it suffices to place one point on each odd component and fill by pairs, since there are at most \(g+1\) real components by Harnack's inequality. If every class in that image has a reduced totally real representative, the same openness argument makes the image all of \(\Pic^n(\R)\), forcing \(s(C)\le n\) by adding copies of a real point. Thus unboundedness of \(s(C)\) in \cite[Theorem~B(ii)]{BKP} already implies an obstruction to uniform separation over \(\R\).

Le, Manevich and Plaumann \cite[pp.~123--124]{LMP} discuss the simple totally real divisor bound and give a plane quartic with a line section \(4P\) but no simple totally real line section. Proposition~\ref{arc} gives explicit curves over \(\Q\) in every genus \(g\ge2\), with a rational point and uniqueness in an entire prescribed range of degrees.

\subsection{A real class that forces a collision}

\begin{proposition}[A forced multiple point]\label{arc}
For every \(g\ge2\) and \(M\ge2\) there exist a curve \(C/\Q\) of genus \(g\) and a rational point \(P\) such that, simultaneously for every \(2\le n\le M\), the only effective totally real divisor in \(|nP|\) over \(\R\) is \(nP\).
\end{proposition}
\begin{proof}
Set \(t=1/(16M)\) and consider the elliptic curve with origin at infinity
\[
                E:\quad Y^2=(t^2-X)(X^2+1),\qquad Q=(0,t).
\]
Let \(C\) be the smooth projective curve with function field obtained by adjoining
\begin{equation}\label{double}
            Z^2=X\prod_{j=2}^{g-1}(j-X)
\end{equation}
to \(\Q(E)\), taking the empty product to be one. The right hand side has simple zeros at two geometric points above each of its \(g-1\) roots. Its only pole is at infinity, of order \(2(g-1)\). Thus the cover \(\pi:C\to E\) is geometrically connected with \(2g-2\) simple branch points, and Riemann--Hurwitz gives genus \(g\). The unique point \(P\) over \(Q\) is rational.

The real group \(E(\R)\) is a circle, since the cubic has just one real root. Its affine points satisfy \(X\le t^2\). All the factors \(j-X\) in \eqref{double} are positive there, so the real image of \(C\) is the closed arc \(0\le X\le t^2\). There is no real lift of infinity, since \(u=X/Y\) gives \(X\sim-u^{-2}\), so the right hand side of \eqref{double} has leading term \(-u^{-2(g-1)}\) in this real local parameter.

Use the invariant differential \(dX/Y\) to measure length. The period \(\Omega\) of the circle is at least one, since over \([-1,0]\) both branches satisfy \(|Y|\le2\). The arc, oriented from its endpoint \(Q\), has length
\[
       \lambda=2\int_0^{t^2}\frac{dX}{\sqrt{(t^2-X)(X^2+1)}}
                    \le4t,\qquad n\lambda\le M\lambda\le\tfrac14<\Omega .
\]
Integrating the invariant differential with the chosen sign identifies the group with \(\R/\Omega\Z\). In this coordinate every \(\pi(P_i)-Q\), for \(P_i\in C(\R)\), has a lift in \([0,\lambda]\). If \(\sum_{i=1}^n P_i\sim nP\), pushforward gives \(\sum_i(\pi(P_i)-Q)=0\) in the group. The lifted sum lies in \([0,\Omega)\), hence is zero. Every term vanishes and the fiber above \(Q\) forces \(P_i=P\) for all \(i\).
\end{proof}

Thus the input tuple \((P,\ldots,P)\) for \(\R^n\) exists, but the algebra \(\R^n\) cannot occur on a reduced member. The example varies the curve with \(M\). For a fixed real curve Proposition~\ref{infinity} excludes this behavior in large degree.

\subsection{A lower bound at finite places}

\begin{example}\label{lower}
For \(g\ge2\) take the smooth completion of \(y^2=x^{2g+1}-1\) over \(\Q\), with point \(P\) at infinity. The functions \(1,x,\ldots,x^g\) form a basis of \(H^0(C,\OO_C(2gP))\) by their pole orders and Riemann--Roch. Consequently each member of \(|2gP|\) is pulled back from a degree-\(g\) divisor on the line. At a finite place with completion \(K\), take \(R=K\times A\) with \(A/K\) a field of degree \(2g-1\), for example the unramified one. The constant tuple at \(P\) gives the class. A reduced member containing a closed point of degree \(2g-1\) would map that point to one of degree at most \(g\) with residue degree at most two. The odd number \(2g-1\) would then be at most \(g\), a contradiction.
\end{example}

\section{From a linear system to a single field}\label{hilbert}

We give the specialization argument in the complete linear system. Working there keeps the prescribed class fixed throughout.

\begin{lemma}[Specialization with local conditions]\label{specialize}
Fix a nonempty open \(U\subseteq C\). Suppose \(n\ge2g+2\), or \(g\le1\) and \(n\ge2\). Let \(\LL\) have degree \(n\). If \(|\LL|\) has a reduced member of algebra \(R_v\) over \(k_v\) at each \(v\in T\), then the conclusion of Theorem~\ref{main}\textup{(ii)} holds with the stated Galois group and disjointness. The global divisor can be required to lie in any prescribed neighborhoods of the given reduced members.
\end{lemma}
\begin{proof}
Let \(W\) be the open of reduced divisors in the projective space \(|\LL|\). Over \(W\), ordering the \(n\) geometric points gives a finite \'etale \(\sym_n\)-torsor \(Z\). We first verify that \(Z\) is geometrically integral.

Work over \(\ol k\). For \(n\ge 2g+2\), a pair of distinct points imposes two independent linear conditions by Riemann--Roch. Thus the incidence of divisors through an ordered pair of distinct points is a projective bundle over \(C^2\) minus the diagonal. Its restriction to reduced divisors is nonempty and irreducible. This proves double transitivity on the \(n\) points. For any \(P\in C(\ol k)\), the system \(|\LL(-2P)|\) is base point free. A general section yields, as a section of \(\LL\), one double zero at \(P\) and simple zeros elsewhere. Vary this section in a pencil by adding a parameter times a section nonzero at \(P\). The parameter on the incidence curve then vanishes to order two at \(P\), and the other sheets are unramified there. Inertia gives a transposition. Double transitivity gives all transpositions, proving full symmetric monodromy.

For \(g=1,\ n=3\), the ordered-pair argument still works. Choose \(P\) with \(\LL\not\simeq\OO_C(3P)\), possible since multiplication by three has finite fibers. The residual divisor has degree one and avoids \(P\), giving the same transposition. For \(g=1,\ n=2\), the complete system defines a separable double cover from a geometrically integral curve, so the group is \(\sym_2\). In all cases the action on orderings is transitive, as required.

At each \(v\in T\) the algebra of a reduced divisor is constant up to isomorphism on a small analytic neighborhood. Indeed, over a finite Galois splitting field the points move in disjoint neighborhoods by the implicit function theorem. Choose the neighborhoods equivariantly by shrinking them over the finite group. Uniqueness of each local branch preserves the Galois action on the labels. In particular, starting from an identification with \(R_v\), the equivariant bijection of geometric points transports that identification to nearby divisors. Their labelled tuples approach the original tuple in \(C(R_v)\). We may also avoid the finite complement of \(U\), since the system is base point free and a proper linear subspace has empty interior.

Let \(B/k\) be a finite Galois extension containing the field to be avoided. The finite \'etale cover \(Z\times_k\Spec B\to W\) is integral, since \(Z\) is geometrically integral. Hilbert irreducibility with weak approximation \cite[Sections~3.3--3.5, Theorem~3.5.3]{Serre} gives a \(k\)-point in the prescribed neighborhoods with connected fiber for this cover, outside the closed locus meeting \(C\setminus U\). Indeed the exceptional set for connectedness is thin, and a thin subset of projective space can be avoided by imposing additional open conditions at finitely many other places.

The fiber of \(Z\) itself is therefore a field of degree \(n!\). The Galois action on the orderings is transitive, so the action on the divisor points has image \(\sym_n\). The divisor is a closed point, and the field of an ordering is its normal closure. Connectedness after tensoring with \(B\) gives the required disjointness. Adjoin each new normal closure to \(B\) before repeating.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{main} and~\ref{threshold}]
A closed point in (ii) gives the tuple in (i) by base change. Conversely, take the maximum of \(N_{\rm fin}(g)\) and the bounds of Proposition~\ref{infinity} at the real places of \(k\). The two local propositions give reduced members at all prescribed places. At finite places Proposition~\ref{nonarch} first separates the given witnesses inside the required neighborhoods. Apply Lemma~\ref{specialize} with the transported labels just described. At real places we prescribe the algebra only, since the construction of Proposition~\ref{infinity} may change the tuple substantially.

Every real place of a finite extension restricts to a real place of \(k\) with unchanged completion. At complex and finite places the bound is independent of the field. Thus the same maximum works after every finite base change. If no real condition is imposed, \(N_{\rm fin}(g)\) alone works. Example~\ref{lower} and Proposition~\ref{arc} prove the two limitations.
\end{proof}

\begin{example}[Local data from a point outside the open set]
Let \(C\) have genus one with origin \(P\) over \(\Q\), and put \(U=C\setminus\{P\}\). In degree five prescribe
\[
 R_2=\Q_2(\sqrt{2})\times\Q_2(\sqrt[3]{2}),\qquad
 R_3=\Q_3^5,\qquad R_\infty=\R\times\C^2.
\]
The polynomials \(X^2-2\) and \(X^3-2\) are Eisenstein at \(2\). The class of \(5P\) satisfies all three local conditions using only the excluded point \(P\). The theorem gives degree-five points on \(U\) with these completions and group \(\sym_5\). Their five conjugates sum to the origin in the elliptic curve group.
\end{example}

\begin{example}[A quintic with a specified ramified factor]\label{quintic}
Consider \(C:y^2=x^3-x\) over \(\Q\) with origin \(P\) at infinity. The function \(xy-1\) has a single pole of order five at \(P\). Its zero divisor has algebra defined by
\[
                    f(X)=X^5-X^3-1,
\]
since \(y=1/x\) there. The following factorizations are over the indicated prime fields.
\[
\begin{array}{c|l}
p & f\bmod p\\ \hline
2 & X^5+X^3+1\\
3 & (X^2+X-1)(X^3-X^2+X+1)\\
7 & (X+3)^2(X^3+X^2-2X+3)
\end{array}
\]
At \(2\) there is no root and the irreducible quadratic does not divide \(f\). Both factors modulo \(3\) and the cubic modulo \(7\) are irreducible by the root test. The other block modulo \(7\) is a repeated linear factor. Thus the divisor is a degree-five closed point in \(|5P|\). The Galois group contains a five-cycle and an element of cycle type \((2,3)\), whose cube is a transposition. The five-cycle conjugates the transposition to the edges of a connected graph on five letters, giving \(\sym_5\).

At \(7\), Hensel lifting of the two coprime blocks gives a quadratic polynomial and an irreducible cubic defining an unramified extension. The discriminant of \(f\) is \(3017=7\cdot431\). The cubic has square discriminant over \(\Q_7\), since its splitting group is cyclic of order three. The resultant enters the product discriminant as a square, and \(431\equiv4\bmod 7\). The quadratic discriminant thus has square class \(7\) in \(\Q_7^\times\), so the quadratic is irreducible over \(\Q_7\) and defines \(\Q_7(\sqrt7)\). At \(2063\) all five factors split, with roots \(99,136,803,1137,1951\) modulo \(2063\). At infinity there is one real root, as both turning values of \(f\) are negative. Theorem~\ref{main} reproduces these completions on infinitely many fields with successively linearly disjoint normal closures while keeping the class of \(5P\).
\end{example}

\section{What can finitely many completions determine?}\label{fields}

Let \(\mathcal F_n(k)\) denote the degree-\(n\) fields up to \(k\)-isomorphism. A basic neighborhood of \(K\in\mathcal F_n(k)\) consists of fields with the same algebras
\[
                 R_v(K)=K\otimes_k k_v
\]
at a finite set of places. We need no separation assumption on this topology. For a nonempty open \(U\subseteq C\) set
\[
 \mathcal P_n(U)=\{K\in\mathcal F_n(k):U(K)\ne\varnothing\}.
\]
This tests existence of a point, which may be defined over a proper subfield of \(K\).

Let \(\mathcal B_n\) be the closure, in the product topology, of the diagonal image of the degree-\(n\) line bundles on \(C\) over \(k\) in
\(\prod_v\Pic^n_{C/k}(k_v)\). This is a compact set and can be empty.

\begin{theorem}[Closure of the set of point fields]\label{closure}
For \(n\ge N(C/k)\) and \(K\in\mathcal F_n(k)\),
\begin{equation}\label{criterion}
 K\in\ol{\mathcal P_n(U)}
   \quad\Longleftrightarrow\quad
 \mathcal B_n\cap\prod_v \imA_{R_v(K)}(C)\ne\varnothing.
\end{equation}
This closure is independent of \(U\). In every neighborhood of such a \(K\) there are infinitely many residue fields of degree-\(n\) closed points of \(U\) satisfying the normal closure and disjointness conclusions of Theorem~\ref{main}.
\end{theorem}
\begin{proof}
Suppose \(K\) belongs to the closure and fix a finite set \(T\). Choose \(M\in\mathcal P_n(U)\) agreeing with \(K\) at \(T\). A point \(x\in U(M)\) gives the global divisor \([x]_M\), of degree \(n\) even if some conjugates coincide. Its class meets all the conditions at \(T\). Each local condition is closed by Corollary~\ref{open}. The finite intersection property on \(\mathcal B_n\) gives the right side of \eqref{criterion}.

Conversely fix a tuple in that intersection. The conditions at any finite set of places are open by the same corollary. By the definition of \(\mathcal B_n\), an actual global line bundle satisfies these finitely many conditions. Theorem~\ref{main} gives the asserted fields. The right side of \eqref{criterion} does not involve \(U\).
\end{proof}

The next application fixes a field carrying no point \emph{before} the places are chosen. This order of quantifiers is essential if the choice of places may depend on earlier answers.

\begin{corollary}[A fixed field with no finite local certificate]\label{adaptive}
Let \(U=Y_0(23)\) over \(\Q\). There is a positive-density set of primes \(\ell\) with the following property. For each \(r\ge1\) put \(n=\ell^r\). There are infinitely many cyclic degree-\(n\) fields \(K/\Q\) with \(U(K)=\varnothing\). For each such \(K\), every finite set of places \(T\) and every finite extension \(B/\Q\), there are infinitely many degree-\(n\) fields \(M\) with
\[
  M\otimes_\Q\Q_v\simeq K\otimes_\Q\Q_v\ (v\in T),\qquad
  U(M)\ne\varnothing,\qquad \Gal(\widetilde M/\Q)\simeq\sym_n ,
\]
where the normal closure \(\widetilde M\) is linearly disjoint from \(BK\). The same statement holds with the condition of having a point on \(U\) replaced throughout by representability of one fixed simple rank-three matroid.
\end{corollary}
\begin{proof}
The rational points of \(C=X_0(23)\) are the two cusps. The genus is positive and all geometric endomorphisms of the Jacobian are defined over \(\Q\), as recalled in \cite[proof of Corollary~1.5]{MR}. By Mazur and Rubin \cite[Definition~1.1 and Theorem~1.3]{MR}, for a positive-density set of primes \(\ell\) and every \(r\ge1\) there are infinitely many cyclic extensions \(K/\Q\) of degree \(n=\ell^r\) with \(C(K)=C(\Q)\). Remove the finitely many primes below \(N(C/\Q)\), and fix such a \(K\). A rational cusp \(P\) supplies the class of \(nP\) for every local algebra of dimension \(n\). Apply Theorem~\ref{main} on the open \(U\) with the prescribed algebras \(R_v(K)\) and avoidance field \(BK\).

For the matroid assertion take an affine presentation of \(U\), the complement of a nonempty finite set in a projective curve. Clear denominators to obtain a finite-type \(\Z\)-algebra with this generic fiber, adjoining redundant variables with defining equations if necessary to have at least two variable lines in the construction below. By Cartwright's version of Mn\"ev universality \cite[Theorem~5.3]{Cartwright}, a rank-three matroid has realization space an open subset of the product of this affine scheme with affine space, projecting surjectively onto the scheme. Over each number field the fiber over a rational point is a nonempty open of affine space and has a rational point. To pass from a point of the realization space to a configuration over the same field, take the marked \(0,1\) points on two distinct variable lines through the common point. The four labels form a projective frame. Its normalization gives a unique representative, which descends to the field of the point. Hence representability is equivalent to the point condition. Removing loops and retaining one element of each parallel class preserves rank and representability.
\end{proof}

For this \(K\), any procedure using only the degree and the isomorphism types \(R_v(K)\) that terminates with a negative answer has queried only finitely many places. On one of the fields \(M\) above, a deterministic procedure follows the same sequence of queries and returns the same answer. It cannot be correct on all fields of that degree. The argument makes no claim about procedures given defining equations of the field.

\section{Multiplicities of local factors on varieties}\label{vectors}

We now fix a nonempty finite set \(T\) of places of \(k\). At each \(v\in T\) fix a finite list \(\mathcal A_v\) of pairwise nonisomorphic finite extensions of \(k_v\). We allow arbitrary repetitions of the listed fields. All schemes below are over \(k\) unless a different field is specified. For a finite \'etale \(k\)-algebra \(E\) write \(m(E)=m\) if
\begin{equation}\label{record}
  E\otimes_k k_v\simeq\prod_{A\in\mathcal A_v}A^{m_{v,A}}
                       \qquad(v\in T).
\end{equation}
Algebras with an unlisted factor are omitted. The multiplicities are nonnegative integers satisfying the equalities
\[
       \sum_{A\in\mathcal A_v}[A:k_v]m_{v,A}=|m|
                   \qquad(v\in T),
\]
where the common value \(|m|\) is the degree. For a \(k\)-scheme \(V\) put
\[
 \mathcal P(V)=\{m(L):L/k\text{ a finite field extension},\ V(L)\ne\varnothing\},
 \qquad \Gamma(V)=\langle\mathcal P(V)\rangle .
\]
Here the brackets mean the additive monoid including zero. A nonzero member of \(\Gamma(V)\) is precisely a vector realized by a finite \'etale algebra carrying a point, since taking direct products adds the vectors.

Let \(\mathcal C(V)\) be the cone in real coordinates given by nonnegativity, the equalities of the weighted sums above, and the conditions \(m_{v,A}=0\) whenever \(V(A)=\varnothing\).

\begin{theorem}[From products to closed points]\label{monoid}
Let \(V/k\) be a positive-dimensional smooth geometrically integral quasi-projective variety.
\begin{enumerate}
\item The monoid \(\Gamma=\Gamma(V)\) is finitely generated and spans the cone \(\mathcal C(V)\). One can choose one field vector on each extreme ray so that \(\Gamma\) is a finite union of translates of the monoid generated by these vectors.
\item There exists \(n_0\), depending on \(V\) and the lists at \(T\), such that for every nonempty open \(U\subseteq V\) and every \(m\) of degree \(n\ge n_0\),
\begin{equation}\label{monoidtest}
 m\in\Gamma
 \quad\Longleftrightarrow\quad
 m=m(k(z))\text{ for some degree-}n\text{ closed point }z\in U .
\end{equation}
One may require group \(\sym_n\) and successive disjointness as in Theorem~\ref{main}. In particular the closed points of each such realized type are Zariski dense in \(V\).
\item For a face \(F\) of \(\mathcal C(V)\), let \(\Gamma_F=\Gamma\cap F\) and let \(\Z\Gamma_F\) be the lattice it generates. There is a \(c\in\Gamma_F\) with
\[
                  c+(F\cap\Z\Gamma_F)\subseteq\Gamma_F .
\]
For every nonempty open \(U\subseteq V\) and any nonzero integral \(m\) in the relative interior of \(F\), there is a \(q_0\) such that for every integer \(q\ge q_0\),
\(q m\in\mathcal P(U)\) if and only if \(q m\in\Z\Gamma_F\).
\end{enumerate}
\end{theorem}

In (ii) a bound on total degree suffices even near the boundary, where some nonzero multiplicities may stay equal to one. The test there uses the monoid itself. The lattice test in (iii) is an interior statement.

\subsection{Producing a field on each ray}

Take a smooth projective compactification \(W\) of \(V\) by resolution in characteristic zero \cite{Hir}. We use two elementary geometric observations.

First, if \(V(A)\ne\varnothing\) for \(A/k_v\) finite, there is a closed point of \(V\) whose residue field embeds over \(k\) into \(A\). Indeed take \'etale coordinates defined over \(k\) near the given point. The elements of \(A\) algebraic over \(k\) are dense in \(A\). At a finite place approximate the minimal polynomial of a primitive element over \(k_v\) by polynomials over \(k\). A nearby root belongs to \(A\) by Hensel's lemma and still generates it over \(k_v\) by Krasner's lemma. Approximate coordinates in the resulting power basis by \(k\)-coefficients. At infinity the density follows from density in \(k_v\) and, if necessary, adjoining \(i\). The local inverse in the \'etale chart above algebraic coordinates has algebraic coordinates by quasi-finiteness.

Second, a smooth projective geometrically integral variety of dimension at least two contains a smooth geometrically integral curve through any finite set of closed points. Use successive general hypersurfaces of sufficiently high degree containing the given reduced point scheme. Away from the points, Bertini applies since the system separates points and tangent directions there and is birational onto its image. At the points the linear terms can be prescribed by surjectivity on the finite first infinitesimal neighborhoods, so smoothness there is open and achievable. These conditions define a nonempty open over \(k\), which has \(k\)-points in the parameter space. In dimension one use the variety itself.

\begin{proof}[Proof of Theorem~\ref{monoid}(i)]
Every field vector lies in the indicated cone. If some place has no viable factor, the cone and monoid are zero. Otherwise the degree-one slice is a product of simplices after rescaling each coordinate by its local degree. An extreme ray therefore chooses one viable \(A_v\) at each place.

By the observations above take a smooth projective curve \(D\subseteq W\) meeting \(V\) with a point over every \(A_v\). Choose a positive-degree line bundle \(\mathcal B\) on \(D\), replacing it by a power so that its degree \(b\ge 2g(D)+2\) is divisible by all \(d_v=[A_v:k_v]\). Set \(R_v=A_v^{b/d_v}\). Choose a tuple over each \(R_v\), with class \(H_v\in\imA_{R_v}(D)\). We take the power large enough that Corollary~\ref{open} applies to these local algebras.

We use compactness of the local Picard groups, as in Moret-Bailly \cite[Lemmas~3.7.2, 3.9 and 3.9.2]{MB}. In additive notation put
\[
            \eta=([\mathcal B_{k_v}]-H_v)_{v\in T}
                     \in\prod_{v\in T}\Pic^0_{D/k}(k_v).
\]
Arbitrarily large positive multiples \(s\eta\) are arbitrarily close to zero, by taking differences along a convergent subsequence. Thus \(H_v+s\eta_v\in\imA_{R_v}(D)\) simultaneously. Adding \(s-1\) copies of \(H_v\) gives the class of \(\mathcal B^{\otimes s}\) in \(\imA_{R_v^s}(D)\). This step allows repetitions. Theorem~\ref{main} on \(D\cap V\) now gives a field vector on the chosen ray.

Let \(u_1,\ldots,u_a\) be the resulting ray vectors. Every integral point of the cone can be written
\[
                    y+\sum_{i=1}^a c_i u_i,\qquad c_i\in\Z_{\ge0},
\]
where \(y\) ranges over a finite set. Take integer parts of the coefficients in a nonnegative real expression to leave a bounded integral remainder. For fixed \(y\) the tuples giving elements of \(\Gamma\) form an upward closed set for the coordinatewise order. There are only finitely many minimal tuples by Dickson's lemma, since every infinite sequence has a subsequence nondecreasing in each coordinate. This gives the asserted finite union and finite generation.
\end{proof}

\subsection{One bound for every open subset}

\begin{proof}[Proof of Theorem~\ref{monoid}(ii)]
Only the forward implication needs proof. If \(\Gamma=\{0\}\), the assertion is vacuous. Otherwise choose finitely many generators \(p_i\in\mathcal P(V)\) by decomposing a finite generating set into field vectors. Let \(L_i\) be witnesses. A point of \(V(L_i)\) can have a smaller field of definition. Append a primitive element of \(L_i/k\) as a coordinate on \(\A^1\). This gives a closed point \(P_i\) on \(V\times\A^1\) with residue field exactly \(L_i\). Translating each primitive element by a suitable constant in \(k\) makes the \(P_i\) distinct.

Cut a smooth geometrically integral complete intersection curve \(D\) through the \(P_i\) in \(W\times\PP^1\) by the preceding Bertini argument. Take the hypersurface degrees sufficiently high and fix them. Let \(H\) be very ample on \(W\) and put
\[
                    e=\deg_D(\operatorname{pr}_1^*H)>0 .
\]
Positivity follows by intersecting a pullback hyperplane with the ample complete intersection. Thus the projection is nonconstant. Intersection theory and adjunction show that \(e\) and the genus depend only on the chosen divisor classes. Choose
\[
                  n_0=\max\{N(D/k),\,2g(D)+2,\,e+1\}.
\]

Let \(m=\sum_i c_i p_i\) have degree \(n\ge n_0\). On \(D\) the line bundle
\(\OO_D(\sum_i c_iP_i)\) satisfies the local tuple condition for the algebras in \eqref{record}, using \(c_i\) copies of each \(P_i\). Propositions~\ref{nonarch} and~\ref{infinity} give reduced local divisors of the prescribed types on \(D\).

\hd{Varying the curve}
To obtain a bound independent of \(U\), consider the open \(S\) of smooth geometrically integral curves in the product of the hypersurface systems through the marked points. The universal curve is smooth over \(S\). The marked points give relative effective Cartier divisors \(P_i\times S\), as one sees after splitting their residue fields into sections. Their indicated sum defines a relative line bundle. Since \(n>2g(D)-2\), vanishing of \(H^1\) and cohomology and base change \cite[Chapter~III, Section~12]{Hartshorne} give a projective bundle of complete linear systems over \(S\).

The reduced locus in this bundle carries a finite \'etale universal divisor of degree \(n\). Its local algebra is locally constant by the branch argument of Lemma~\ref{specialize}. The projection of the bundle is smooth and hence open on local points, so for each \(v\in T\) the prescribed reduced type persists for all parameters in some neighborhood of \(D\) in \(S(k_v)\).

Curves meeting \(U\times\A^1\) form a nonempty open of \(S\). Openness follows from smoothness of the universal family. To see nonemptiness consider the incidence of a parameter and a point of its curve outside the marks. Before restricting parameters to \(S\), this is a product of projective bundles over the complement of the marks in \(W\times\PP^1\), since the systems have no base points there. It is irreducible. Restricting the parameter to \(S\) and restricting the point to \(U\times\A^1\) are two nonempty open conditions, hence hold together. Weak approximation on the product of projective spaces, with the indicated nonempty Zariski open imposed at one place as well, now gives a \(k\)-member \(D'\) in all the local neighborhoods meeting \(U\times\A^1\).

Apply Lemma~\ref{specialize} on \(D'\) to the system defined by the same marked points. This uses the reduced local divisors just obtained, so there is no need to bound \(N(D'/k)\). We get a degree-\(n\) point \(z'\) in \(D'\cap(U\times\A^1)\) with the required group and disjointness.

\hd{Projecting to \(U\)}
The residue field of \(z'\) has no proper intermediate field since the point stabilizer in \(\sym_n\) is maximal. If its projection \(z\) were \(k\)-rational, a \(k\)-hyperplane for \(H\) through \(z\) missing the generic point of the image curve would pull back to a divisor of degree \(e\) containing \(z'\). This contradicts \(n>e\). Hence \(k(z)=k(z')\), proving \eqref{monoidtest}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{monoid}(iii)]
The generators on a face generate the monoid there. Using their ray vectors as above leaves finitely many remainders \(y\) for the integral points in \(F\cap\Z\Gamma_F\), all in \(\Z\Gamma_F\). Write \(y=a_y-b_y\) with \(a_y,b_y\in\Gamma_F\). Taking \(c=\sum_y b_y\) proves the inclusion. If \(m\) is in the relative interior, \(qm-c\in F\) for all sufficiently large \(q\). When \(qm\) belongs to the lattice the inclusion gives \(qm\in\Gamma_F\), and (ii) applies. The converse is immediate.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Finite-type schemes and a fixed Galois intersection}

A subset of a nonnegative integer lattice is \emph{semilinear} if it is a finite union of translates of finitely generated additive monoids. Equivalently it is definable in Presburger arithmetic \cite{GS}.

\begin{corollary}\label{semi}
Keep the lists at \(T\), and fix a finite Galois extension \(B/k\) and an intermediate field \(J\). For every finite-type \(k\)-scheme \(X\), the set
\[
       \{m(L):L/k\text{ finite},\ L\cap B=J,\ X(L)\ne\varnothing\}
\]
is semilinear, with the fields taken inside a fixed algebraic closure. In particular any Presburger condition on the multiplicities gives an eventually periodic set of possible degrees.
\end{corollary}
\begin{proof}
Stratify \(X_{\rm red}\) into finitely many smooth integral locally closed affine schemes by Noetherian induction. Each stratum \(Y\) is smooth and geometrically integral over the field \(F\) of constants of \(k(Y)\). Indeed \(F/k\) is finite, its elements are regular on \(Y\) by normality, and the function field is regular over \(F\).

First suppose \(B\) contains the normal closures of all these \(F\). A point over an \(L\) in the assertion chooses a stratum and a \(k\)-embedding \(F\hookrightarrow J\). Fix each such choice and work with \(Y\times_F J\). At a place \(w\) of \(J\) above \(v\in T\), list all fields over \(J_w\) whose underlying \(k_v\)-field belongs to \(\mathcal A_v\). There are finitely many, since each listed field admits only finitely many \(k_v\)-embeddings of \(J_w\).

Over \(J\), Theorem~\ref{monoid} shows that the vectors realized with \(L\cap B=J\) agree in all sufficiently large degrees with the finitely generated monoid of this variety. Indeed its positive vectors in that range have witnesses with normal closure disjoint from \(B\) over \(J\). For a zero-dimensional stratum apply the same argument to its product with \(\A^1\), which preserves the set of fields carrying a point. There are only finitely many vectors of bounded degree. Finite modifications preserve semilinearity, and summing multiplicities of like underlying factors over all \(w\mid v\) is a linear projection. This proves the assertion in this case.

In general enlarge \(B\) to a finite Galois \(B'\) containing all the required normal closures, and take the finite union over \(J'\subseteq B'\) with \(J'\cap B=J\). Finally Presburger sets are closed under intersection and projection, and a semilinear subset of the nonnegative integers is eventually periodic.
\end{proof}

For example, at a fixed finite place allow just \(k_v\) and one quadratic extension. One can ask for at least twice as many linear factors as quadratic factors and an odd number of the latter. The resulting set of degrees is eventually periodic even when \(X\) is reducible. The proof gives no general algorithm to extract generators from equations for \(X\).

\begin{corollary}[Unrestricted lists when only degrees are retained]\label{any}
Let \(V\) be as in Theorem~\ref{monoid}. Allow an arbitrary, possibly infinite, set of local field types at each \(v\in T\). Let \(D\) consist of degrees of number fields over \(k\) carrying a \(V\)-point and having only permitted local factors at \(T\). Then \(D\ne\varnothing\) if and only if each place has at least one permitted type carrying a point. If \(D\ne\varnothing\), every sufficiently large multiple of \(\gcd D\) occurs as the degree of a closed point in any given nonempty open of \(V\) with only permitted local factors.
\end{corollary}
\begin{proof}
Necessity follows by restriction. For sufficiency choose one viable type per place and use the ray construction of Theorem~\ref{monoid}(i). Choose finitely many fields witnessing degrees with gcd equal to \(\gcd D\), and retain all their local factors. The monoid of their degrees contains every sufficiently large multiple of this gcd. Indeed, after dividing by the gcd, the residues generated modulo the smallest degree form the whole cyclic group, and one can increase any representative by that smallest degree. Form the same nonnegative combinations of the field vectors and apply Theorem~\ref{monoid}(ii) for the retained finite lists.
\end{proof}

\Needspace{14\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.
\medskip
\begingroup
\setlength{\bibsep}{3pt}

\endgroup
\end{document}